\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}\usepackage[english]{babel}\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[a4paper,left=24mm,right=24mm,top=21mm,bottom=22mm]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\allowdisplaybreaks[2]
\newcommand{\R}{\mathbb R}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\dd}{\,\mathrm d}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}\newtheorem{corollary}[theorem]{Corollary}
\title{A binomial isomorphic invariant for spaces of continuously differentiable functions}
\author{}
\date{9 December 2026}
\begin{document}
\makeatletter
\begin{center}
{\LARGE\bfseries \@title\par}
\vspace{0.6em}
{\normalsize \@date\par}
\end{center}
\makeatother
\vspace{-0.4em}
\begin{abstract}
Inspired by two recent preprints of Samir Hamad on Lipschitz-free spaces and Sobolev spaces, we adapt his oscillatory measure-kernel method to spaces of continuously differentiable functions. We prove that a bounded linear surjection $C^k([0,1]^n)\to C^u([0,1]^m)$, with positive integer parameters, requires $\binom{n+k-1}{k}\geq\binom{m+u-1}{u}$. In particular, $C^1([0,1]^2)$ and $C^1([0,1]^3)$ are not linearly isomorphic. The argument also distinguishes different positive differentiability orders in each fixed dimension at least two.
\end{abstract}

\section{Introduction and main result}
The classification problem in \cite[\S4]{PW} asks whether the dimension of the cube and the differentiability order are invariants of the Banach-space isomorphism classes of spaces of smooth functions, both in the uniform and in the integral norms. In \cite{H1}, Hamad proves nonembeddability of $\mathcal F(\R^m)$ into $\mathcal F(\R^n)$ for $m>n$, where $\mathcal F(M)$ is the closed linear span of point evaluations in $\Lip_0(M)^*$, where $\Lip_0(M)$ consists of Lipschitz functions vanishing at a chosen base point. In \cite{H2}, he obtains a classification of $W^{k,1}$ spaces by dimension and order (with the one-dimensional exception).

Reading these two papers suggests a direct adaptation to the uniform norm: use the measure representation and oscillatory localization of \cite[Lemmas 4--5]{H1}, and the symmetric-tensor description of higher derivatives used in \cite{H2}. The following result concerns $C^k$ spaces themselves, not their Lipschitz-free or Sobolev analogues. It is not a direct application of the stated nonembedding theorem in \cite{H1}; the proof adapts its method. No claim of a new analytic technique is made.

Write $Q_d=[0,1]^d$ and let $C^s(Q_d)$ consist of real functions whose derivatives through order $s$ extend continuously to the closed cube, with the norm
\[
 \|f\|_{C^s}=\max_{|\alpha|\le s}\|\partial^\alpha f\|_\infty.
\]
All operators below are real linear. Put $b(d,s)=\binom{d+s-1}{s}$ for $d,s\ge1$.

\begin{theorem}\label{thm:main}
If $T:C^k(Q_n)\to C^u(Q_m)$ is a bounded linear surjection, where $n,m,k,u\ge1$, then
\begin{equation}\label{eq:main}
 b(n,k)\ge b(m,u).
\end{equation}
Consequently, a linear Banach-space isomorphism implies $b(n,k)=b(m,u)$.
\end{theorem}

\begin{corollary}\label{cor:consequences}
For each positive integer $k$, $C^k(Q_n)\simeq C^k(Q_m)$ if and only if $n=m$. In particular,
\[ C^1([0,1]^2)\not\simeq C^1([0,1]^3). \]
More strongly, there is no bounded linear surjection from $C^1(Q_2)$ onto $C^1(Q_3)$. For every fixed $d\ge2$, $C^k(Q_d)\simeq C^u(Q_d)$ if and only if $k=u$.
\end{corollary}

\section{Measure representation}
Fix a bounded linear operator $T:C^k(K)\to C^u(L)$ with $K=Q_n$ and $L=Q_m$. For $j\ge1$, set $V_j=\Sym^j(\R^n)$, the space of symmetric $j$-linear forms; set $V_0=\R$ and $W=\Sym^u(\R^m)$. Write $D^j f$ for the $j$-th total derivative, including $D^0f=f$. A symmetric $j$-linear form is determined by the coordinates indexed by multiindices of total order $j$, hence $\dim V_j=b(n,j)$ for $j\ge1$ and $\dim W=b(m,u)$.

\begin{lemma}\label{lem:representation}
There are a finite positive Radon measure $\lambda$ on $L\times K$ and bounded Borel matrix fields $B_j(x,z):V_j\to W$, $0\le j\le k$, such that for every $f\in C^k(K)$ and $a\in C(L)$,
\begin{equation}\label{eq:representation}
 \int_L a(x)D^u(Tf)(x)\dd x
 =\sum_{j=0}^k\int_{L\times K}a(x)B_j(x,z)D^jf(z)\dd\lambda.
\end{equation}
Moreover, the first marginal of $\lambda$ satisfies $\lambda(A\times K)\le C\|T\||A|$ for every Borel $A\subset L$, where $|A|$ denotes Lebesgue measure and $C$ depends only on the fixed parameters and norms.
\end{lemma}
\begin{proof}
Put $V_{\le k}=\bigoplus_{j=0}^k V_j$, with the maximum norm on all multiindex coordinates. The map $Jf=(D^jf)_{j=0}^k$ identifies $C^k(K)$ isometrically with a closed subspace $E$ of $C(K;V_{\le k})$. The operator $S=D^uTJ^{-1}:E\to C(L;W)$ is bounded. For each coordinate $S_i$ of $S$ define, on $C(L;E)$,
\[
 \Lambda_i(H)=\int_L [S_i(H(x))](x)\dd x.
\]
The integrand is continuous since $S_i$ is bounded and the evaluation map is jointly continuous. We have
\[
 |\Lambda_i(H)|\le C\|T\|\int_L\|H(x)\|_{C(K;V_{\le k})}\dd x.
\]
Identify $C(L;C(K;V_{\le k}))$ with $C(L\times K;V_{\le k})$ and extend $\Lambda_i$ to this space by Hahn--Banach using the norm on the right, with the constant omitted. That norm is at most the uniform norm times $|L|$. Riesz representation, coordinate by coordinate, therefore gives finite signed Radon measures $\mu_{i,j,\ell}$, with $\ell$ indexing the coordinates of $V_j$.

For an open $A\subset L$, test a single coordinate with continuous scalar functions of uniform norm at most one supported in $A\times K$. The extension bound and the characterization of total variation give $|\mu_{i,j,\ell}|(A\times K)\le C\|T\||A|$. Outer regularity extends the bound to all Borel $A$. Let $\lambda=\sum_{i,j,\ell}|\mu_{i,j,\ell}|$. The Radon--Nikodym derivatives of the signed measures with respect to $\lambda$, chosen Borel and bounded by one, form the matrices $B_j$. Taking $H(x)=a(x)Jf$ in the representation gives \eqref{eq:representation}. Summing the variation bounds gives the marginal estimate.
\end{proof}

\section{Localization of oscillations}
Write $B=B_k$, $V=V_k$. Fix a unit vector $\xi\in\R^m$ and put $c_r(x)=\cos(r\xi\cdot x)$ for positive integers $r$. We first record a compactness observation. If $F_r$ ranges in a relatively compact subset of $C(K;Z)$ for a finite-dimensional space $Z$, and $G(x,z)$ is any bounded measurable linear map from $Z$ to a fixed finite-dimensional space, then
\begin{equation}\label{eq:compact}
 \int_{L\times K}c_r(x)G(x,z)F_r(z)\dd\lambda\longrightarrow0.
\end{equation}
Indeed, for fixed $F$ the pushforward to $L$ of the measure $G(x,z)F(z)\dd\lambda$ has an integrable density by Lemma~\ref{lem:representation}. Extend this density by zero to $\R^m$ and apply the Riemann--Lebesgue lemma coordinatewise. The resulting linear maps of $F$ are uniformly bounded; a finite $\varepsilon$-net of the compact closure of the family gives convergence uniformly on that family.

If $(f_r)$ is bounded in $C^k(K)$, then each family $\{D^jf_r\}$, $j<k$, is relatively compact in the uniform norm by Arzel\`a--Ascoli: its members are uniformly bounded and uniformly Lipschitz on the convex cube. Thus all terms with $j<k$ in \eqref{eq:representation} tend to zero when multiplied by $c_r$ and a fixed bounded test function.

\begin{lemma}\label{lem:localization}
Let $(f_r)$ be bounded in $C^k(K)$ and set $h_r(x,z)=c_r(x)D^kf_r(z)$. Every weak-star subsequential limit $h$ in $L^\infty(\lambda;V)$ satisfies
\begin{equation}\label{eq:line}
 B(x,z)h(x,z)\in\R\xi^{\otimes u}\quad\lambda\text{-a.e.},
\end{equation}
where $\xi^{\otimes u}(w_1,\ldots,w_u)=\prod_{i=1}^u(\xi\cdot w_i)$.
\end{lemma}
\begin{proof}
The sequence $(h_r)$ is bounded. Its bounded weak-star closed ball is metrizable and compact by Banach--Alaoglu and separability of $L^1(\lambda;V^*)$; the latter follows from regularity on the compact metric space $L\times K$. In particular every subsequence has a further weak-star convergent subsequence.

Take $v\perp\xi$ and arbitrary $w_2,\ldots,w_u\in\R^m$ (the list is empty if $u=1$). Define $\ell(A)=A(v,w_2,\ldots,w_u)$ on $W$. For $a\in C_c^\infty(\operatorname{int}L)$ and $\beta$ smooth on a neighborhood of $K$, let
\[
 I_r=\int_{L\times K}a(x)\beta(z)\ell(B(x,z)h_r(x,z))\dd\lambda.
\]
By the Leibniz rule, $D^k(\beta f_r)=\beta D^kf_r+R_r$, where $R_r$ depends linearly on lower derivatives of $f_r$ with fixed smooth coefficients. The family of these remainders is relatively compact in the uniform norm. The families $D^j(\beta f_r)$ for $j<k$ have the same property. Applying \eqref{eq:representation} to $\beta f_r$ with test $a c_r$ and using \eqref{eq:compact} gives
\begin{equation}\label{eq:I}
 I_r=\int_L a(x)c_r(x)\ell(D^uT(\beta f_r)(x))\dd x+o(1).
\end{equation}
Now integrate by parts in the direction $v$. Since $\partial_v c_r=0$ and $a$ has compact support in the interior, \eqref{eq:I} becomes
\[
 I_r=-\int_L (\partial_v a)c_r\,
 \partial_{w_2}\cdots\partial_{w_u}T(\beta f_r)\dd x+o(1).
\]
The functions $T(\beta f_r)$ are bounded in $C^u(L)$. Their displayed derivatives of order $u-1$ form a relatively compact family in $C(L)$. Riemann--Lebesgue and the same finite-net argument (now with Lebesgue measure) yield $I_r\to0$.

Passing to any weak-star limit gives $\int a(x)\beta(z)\ell(Bh)\dd\lambda=0$. Finite sums of products $a\beta$ are dense in $L^1(\lambda)$: polynomials are dense on the cubes by Stone--Weierstrass, and smooth cutoffs in the interior of $L$ can be inserted since $\lambda(\partial L\times K)=0$ by the marginal estimate. The bounded function $\ell(Bh)$ is therefore zero almost everywhere. In an orthonormal basis with first vector $\xi$, take the finitely many choices of $v$ and $w_i$ corresponding to tensor coordinates with at least one transverse index. By symmetry, all these coordinates vanish simultaneously almost everywhere. Only the coordinate in the direction $\xi^{\otimes u}$ can remain. This proves \eqref{eq:line}.
\end{proof}

\section{The rank obstruction and proof of Theorem~\ref{thm:main}}
Assume $p=\dim V<q=\dim W$. For any proper linear subspace $F$ of $W$, the set
\[
 \{\xi\in S^{m-1}:\xi^{\otimes u}\in F\}
\]
has surface measure zero. Indeed, choose a nonzero $\ell\in W^*$ annihilating $F$. The polynomial $P(\xi)=\ell(\xi^{\otimes u})$ is homogeneous of degree $u$ and nonzero: its coefficients are the values of $\ell$ on a symmetric tensor basis, up to nonzero multinomial factors. The zero set of a nonzero polynomial has Lebesgue measure zero (by induction on the number of variables and Fubini). Homogeneity and polar coordinates give the assertion on the sphere.

The incidence set $\{(x,z,\xi):\xi^{\otimes u}\in\ran B(x,z)\}$ is Borel, as membership is equivalent to equality of the ranks of $B$ and of the matrix obtained by adjoining the column $\xi^{\otimes u}$. Since $\operatorname{rank} B\le p<q$, Fubini gives, for surface-almost every $\xi$,
\begin{equation}\label{eq:generic}
 \ran B(x,z)\cap\R\xi^{\otimes u}=\{0\}\quad\lambda\text{-a.e.}
\end{equation}
Fix such a direction, independently of any sequence of input functions. Lemma~\ref{lem:localization} now implies $Bh=0$ for every weak-star subsequential limit of $c_rD^kf_r$ associated with a bounded sequence $(f_r)$.

Choose $\rho\in C_c^\infty(\operatorname{int}L)$ nonnegative with $\int_L\rho\dd x=1$, and define $\Phi_r\in C^u(L)^*$ by
\begin{equation}\label{eq:phi}
 \Phi_r(g)=\int_L\rho(x)c_r(x)\,\partial_\xi^u g(x)\dd x.
\end{equation}
These functionals have uniformly bounded norms. For
\[
 g_r(x)=r^{-u}\cos(r\xi\cdot x-\pi u/2)
\]
we have $\|g_r\|_{C^u}\le1$ and $\partial_\xi^ug_r=c_r$, so $\Phi_r(g_r)=\int\rho c_r^2\dd x\to 1/2$. In particular $\liminf_r\|\Phi_r\|\ge1/2$.

On the other hand, let $(f_r)$ be any bounded sequence in $C^k(K)$. By \eqref{eq:representation} and \eqref{eq:compact},
\[
 \Phi_r(Tf_r)=\int_{L\times K}\rho(x)(Bh_r)(\xi,\ldots,\xi)\dd\lambda+o(1).
\]
Every subsequence has a further weak-star convergent subsequence of $(h_r)$. On it the integral tends to zero, since its limit is the pairing with $Bh=0$, and the fixed matrix-weighted test belongs to $L^1(\lambda;V^*)$. Hence $\Phi_r(Tf_r)\to0$ for every bounded sequence. Taking approximate norm-attaining unit vectors, we obtain $\|T^*\Phi_r\|\to0$. Were $T$ surjective, the open mapping theorem would imply $\|T^*\Phi\|\ge c\|\Phi\|$ for some $c>0$ and every $\Phi\in C^u(L)^*$. This contradicts the lower bound on $\|\Phi_r\|$, and proves \eqref{eq:main}. Applying it to an isomorphism and its inverse proves the last assertion of Theorem~\ref{thm:main}. \hfill$\square$

\section{Consequences and limitations}
For $k=u=1$, the dimension count reduces to $b(d,1)=d$; thus the rank obstruction is exactly the gradient obstruction of \cite{H1}, applied directly to arbitrary operators between $C^1$ spaces. In general, $b(d,s)$ increases strictly in $d$ for fixed $s\ge1$, and $b(d,s+1)/b(d,s)=(d+s)/(s+1)>1$ if $d\ge2$. This proves Corollary~\ref{cor:consequences}. In dimension one, repeated integration identifies $C^s([0,1])$ with $C([0,1])\oplus\R^s$, and the invariant is equal to one there.

The result does not give a complete classification when both parameters vary. For example, $b(2,2)=b(3,1)=3$, so the argument does not distinguish $C^2(Q_2)$ from $C^1(Q_3)$. Equality of the binomial coefficients is only a necessary condition, not a sufficient one established here.

\paragraph{Note on provenance and status.} This working note was developed in a mathematical discussion with ChatGPT (GPT-6.2) after reading the two Hamad preprints. The measure-kernel construction and oscillatory localization are adapted from \cite{H1}; the symmetric-tensor viewpoint is also used in \cite{H2}. The proof above is self-contained relative to standard functional analysis and measure theory and does not rely on the correctness of the main theorems of either preprint. The present adaptation has not yet been independently reviewed; bibliographic priority has not been exhaustively checked.

\end{document}